\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
 pdftitle={Single-subspace localized packing at VC2 dimension one},
 pdfsubject={Shortened manuscript with sharpened all-errors lower bound}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\VC}{\operatorname{VC}_2}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Pack}{\mathsf P_{p,k}}
\DeclareMathOperator{\rad}{rad}
\allowdisplaybreaks[1]

\title[Single-subspace localized packing]{Single-subspace localized packing at VC$_2$ dimension one}
\date{10 December 2026}

\begin{document}
\begin{abstract}
We give lower bounds for single-subspace localized packing by translates in
finite vector spaces over an odd prime field. Writing
$L=\log_p(1/\epsilon)$, we show that sets of VC$_2$ dimension at most one
force codimension at least $L^2+L\log_p L-O_p(L)$ for all sufficiently small
$\epsilon$, for every finite representative budget independent of the ambient
dimension. This refutes the bound with a fixed constant inside the squared
logarithm in Terry--Wolf's localized packing conjecture.
Two tagged quadratic zero sets of VC$_2$ dimension at most two force
codimension at least $2L^2-O_p(L)$. The proofs combine expanding families of
symmetric matrices with rigidity of close quadratic zero sets. A
random-projection avoidance argument gives the additional term for a single
pencil.
\end{abstract}
\maketitle

\section{Introduction}

Throughout, $p$ is an odd prime and all vector spaces are over $\Fp$.
Following \cite[Definition~2.5]{TW26}, a set $A\subseteq G=\Fp^n$
has $\VC(A)\ge k$ if there are $a_1,\ldots,a_k,b_1,\ldots,b_k\in G$
and $c_S\in G$ for every $S\subseteq[k]^2$ such that
\[
 a_i+b_j+c_S\in A\quad\Longleftrightarrow\quad(i,j)\in S.
\]
The dimension is the largest such $k$, or zero if none exists.

We parameterize the conclusion of the single-subspace packing theorem
\cite[Theorem~1.4]{TW26}. For $x\in G$, write $A-x=\{a-x:a\in A\}$.

\begin{definition}\label{def:packing}
For integers $k,R\ge1$, $D\ge0$, and $0<\epsilon<1$, let
$\Pack(\epsilon;R,D)$ mean that for all sufficiently large $n$ and
every $A\subseteq G=\Fp^n$ with $\VC(A)<k$, there are
$g_1,\ldots,g_r\in G$, $1\le r\le R$, such that every $x\in G$
admits a subspace $H_x\le G$ of codimension at most $D$ and a collection
$\Omega_x\subseteq G/H_x$ satisfying
\begin{equation}\label{eq:packing}
 \left|\bigcup_{C\in\Omega_x}C\right|\ge(1-\epsilon)|G|,
 \qquad
 \min_{i\in[r]}|((A-x)\triangle(A-g_i))\cap C|
 <\epsilon|C|
 \quad(C\in\Omega_x).
\end{equation}
The dimension threshold may depend on $p,k,\epsilon,R,D$.
\end{definition}

Terry--Wolf conjecture that this property holds with
$R\le\epsilon^{-O_{p,k}(1)}$ and
$D\le\log_p^2(O_{p,k}(\epsilon^{-1}))$
\cite[Conjecture~1.5]{TW26}. The placement of the constant inside the
logarithm is essential. Our first theorem gives an obstruction already
at VC$_2$ dimension one.

\begin{theorem}[Single pencil]\label{thm:single}
For an integer $m\ge p^6$, put
\[
 \epsilon_m=\frac{p^{-m}}4,\qquad
 b_m=m+\lfloor\log_p m\rfloor-6,\qquad
 d_m=(m-1)(b_m+1).
\]
For every integer $R\ge1$ and all sufficiently large $n$, there is
$A\subseteq G=\Fp^n$ with $\VC(A)\le1$ such that every list of at most
$R$ representatives has a translate $x$ for which
\eqref{eq:packing}, at error $\epsilon_m$, fails for every common
subspace of codimension less than $d_m$.

Consequently, suppose $k\ge2$ and $\Pack(\epsilon;R,D)$ holds for a finite
$R$. If $m=\lfloor\log_p(1/(4\epsilon))\rfloor$ satisfies $m\ge p^6$, then
\begin{equation}\label{eq:single-bound}
 \begin{split}
 D&\ge(m-1)\bigl(m+\lfloor\log_p m\rfloor-5\bigr)\\
  &\ge m^2+m\log_p m-7m-\log_p m+6.
 \end{split}
\end{equation}
In particular, for $L=\log_p(1/\epsilon)$,
\begin{equation}\label{eq:single-asymptotic}
 D\ge L^2+L\log_p L-O_p(L)
\end{equation}
for every sufficiently small $\epsilon$.
\end{theorem}

For fixed $C>0$, $(\log_p(C/\epsilon))^2=L^2+O_{p,C}(L)$.
Thus \eqref{eq:single-asymptotic} refutes the conjectured codimension bound,
even if the representative budget is any finite function of $\epsilon$
independent of the ambient dimension.

\begin{theorem}[Two tagged pencils]\label{thm:two-tag}
Let $m\ge2$ be an integer and $0<\epsilon\le p^{-m-1}/10$.
For every integer $R\ge1$ and all sufficiently large $n$, there are homogeneous
quadratic maps $Q_0,Q_1:\Fp^n\to\Fp^m$ such that
\[
 A=\bigl(\{0\}\times Q_0^{-1}(0)\bigr)
   \cup\bigl(\{1\}\times Q_1^{-1}(0)\bigr)
 \subseteq\Fp\oplus\Fp^n
\]
has $\VC(A)\le2$, and every list of at most $R$ representatives has a
translate $x=(0,x')$ for which no common subspace of codimension less
than $2m(m-1)$ satisfies \eqref{eq:packing}. This remains true with
weak local disagreement $\le\epsilon|C|$.

Consequently, if $k\ge3$, $0<\epsilon\le p^{-3}/10$, and
$\Pack(\epsilon;R,D)$ holds for finite $R$, then
\[
 D\ge2m_\epsilon(m_\epsilon-1),\qquad
 m_\epsilon=\left\lfloor\log_p\frac1{10p\epsilon}\right\rfloor.
\]
In particular, $D\ge2L^2-O_p(L)$.
\end{theorem}

Both obstructions require one common subspace for the good cosets of a
fixed translate. They do not address packing with varying subspaces
\cite[Theorem~1.3]{TW26}. It remains open whether the single-subspace
formulation admits $D=O_{p,k}(L^2)$ with a representative budget polynomial
in $1/\epsilon$.

The proof has three ingredients. High-rank quadratic zero sets are rigid
on cosets of bounded codimension. Expanding matrix families convert this
rigidity into dimension constraints. For one pencil, a projection argument
shows that these constraints leave too many points unmatched; for two
pencils, joint expansion suffices.

\section{Quadratic estimates and rigidity}

For symmetric matrices $M_1,\ldots,M_m$ on $G=\Fp^n$, write
\[
 Q(z)=(z^\top M_tz)_{t=1}^m,\qquad
 \beta(u,v)=(u^\top M_tv)_{t=1}^m,\qquad
 r_Q=\min_{a\in\Fp^m\setminus\{0\}}\rank\left(\sum_ta_tM_t\right).
\]
This is the rank convention of \cite[Definition~2.6]{TW26}.
We use the standard dot product, so $\dim H^\perp=\codim H$.
Polarization gives
\begin{equation}\label{eq:polarization}
 Q(u+v)=Q(u)+2\beta(u,v)+Q(v).
\end{equation}
More generally, for $q(z)=z^\top Nz+\lambda\cdot z+\kappa$ with $N$ symmetric,
\begin{equation}\label{eq:rectangle}
 \begin{split}
 &q(u+v+c)-q(u+v'+c)-q(u'+v+c)+q(u'+v'+c)\\
 &\hspace{35mm}=2(u-u')^\top N(v-v').
 \end{split}
\end{equation}
The rectangle sum is independent of $c$.

The next estimate is the affine version of the quadratic atom count
in \cite[Lemma~2.8]{TW26}. We retain the short proof because we will
apply it to pencils translated by different vectors.

\begin{lemma}[Affine quadratic counts]\label{lem:counts}
Let $f=(f_1,\ldots,f_q):\Fp^n\to\Fp^q$, where
$f_j(z)=z^\top N_jz+\lambda_j\cdot z+\kappa_j$ and the $N_j$ are symmetric.
Suppose every nonzero combination of the $N_j$ has rank at least $r$.
For an affine subspace $C=c+H$ of codimension $s$ and any $a\in\Fp^q$,
\[
 \left|\frac{|\{z\in C:f(z)=a\}|}{|C|}-p^{-q}\right|
 \le p^{-(r-2s)/2}.
\]
\end{lemma}
\begin{proof}
By \cite[Lemma~5.2]{TW26}, restriction of each quadratic part to $H$
has rank at least $r-2s$. If $B$ has rank $\rho$ on $H$, differencing
and character orthogonality give, for every linear $\ell$,
\[
 \left|\mathbb E_{h\in H}
  e^{2\pi i(B(h,h)+\ell(h))/p}\right|^2
 \le\frac{|\rad B|}{|H|}=p^{-\rho}.
\]
Indeed, after squaring, the inner character sum in the base point
vanishes unless the difference lies in $\rad B$.
Expanding the indicator of $f(z)=a$ in characters of $\Fp^q$ and
applying this bound to its nontrivial terms proves the claim.
\end{proof}

\begin{lemma}\label{lem:quadratic-vc}
The common zero set of any finite family of affine quadratic polynomials
has VC$_2$ dimension at most one.
\end{lemma}
\begin{proof}
In a shattered $2\times2$ grid, the full pattern makes the
coordinatewise rectangle sum \eqref{eq:rectangle} zero.
The pattern with one corner missing then makes the value at that corner
zero as well, a contradiction.
\end{proof}

\begin{lemma}[Rigidity on a coset]\label{lem:rigidity}
Let $A=Q^{-1}(0)$ and let $C=c+H$, where $\codim H=s$.
If $r_Q\ge2s+2m+6$ and
\[
 |((A-x)\triangle(A-g))\cap C|<\frac{10}{9}p^{-m}|C|,
\]
then $Q(z+x)=Q(z+g)$ for every $z\in C$, and
$M_t(x-g)\in H^\perp$ for all $t$.
\end{lemma}
\begin{proof}
Put $B_u=\{z\in C:Q(z+u)=0\}$ and
$\eta=p^{-(r_Q-2s)/2}\le p^{-m}/27$.
Lemma~\ref{lem:counts} gives $|B_x|,|B_g|\ge(p^{-m}-\eta)|C|$.
The difference $\Delta(z)=Q(z+x)-Q(z+g)$ is affine-linear.
If it is a nonzero constant on $C$, then $B_x\cap B_g=\varnothing$.
If it is nonconstant, the zero set $J$ of a nonconstant coordinate
is an affine hyperplane in $C$, and
\[
 |B_x\cap B_g|\le|B_g\cap J|
 \le p^{-m}|J|+p^{-(r_Q-2(s+1))/2}|J|
 =(p^{-m-1}+\eta)|C|.
\]
Thus, unless $\Delta\equiv0$,
\[
 |B_x\triangle B_g|
 \ge\bigl(2(1-p^{-1})p^{-m}-4\eta\bigr)|C|
 \ge\frac{32}{27}p^{-m}|C|,
\]
contrary to the hypothesis. Finally, $\Delta\equiv0$ implies
$2\beta(h,x-g)=\Delta(z+h)-\Delta(z)=0$ for every $h\in H$.
\end{proof}

\section{Expanding symmetric matrix families}

\begin{lemma}\label{lem:expansion}
Let $q\ge2$, $h_0\ge1$, and $n\ge2qh_0^2+h_0+4$ be integers.
There are symmetric $n\times n$ matrices $M_1,\ldots,M_q$ such that
\[
 \rank\left(\sum_ta_tM_t\right)\ge\lceil n/2\rceil
 \quad(a\in\Fp^q\setminus\{0\}),
\]
and
\begin{equation}\label{eq:expansion}
 \dim\left(\sum_tM_tU\right)\ge(q-1)\dim U
 \qquad(1\le\dim U\le h_0).
\end{equation}
\end{lemma}
\begin{proof}
Choose the $M_t$ independently and uniformly from $\Sym_n(\Fp)$.
There are at most $3p^{j(n-j)}$ subspaces of dimension $j$:
the Gaussian binomial formula gives the factor
$\prod_{\ell\ge1}(1-p^{-\ell})^{-1}
\le e^{3/(2(p-1))}<3$.
For independent $z_1,\ldots,z_j$, the map
$N\mapsto(Nz_i)_i$ on $\Sym_n(\Fp)$ has image dimension
$jn-\binom j2$.
Indeed, after a congruence its kernel is the space of symmetric matrices
supported on the final $(n-j)\times(n-j)$ block.
Its image is uniform when $N$ is uniform.

For fixed $a\ne0$, the combination $M_a=\sum_ta_tM_t$ is uniform.
Set $k=\lfloor n/2\rfloor+1$. If $\rank M_a<\lceil n/2\rceil$,
its kernel contains a $k$-space. Hence the probability that any such
combination has low rank is at most
\[
 3p^{q+k(n-k)-kn+\binom k2}
 =3p^{q-k(k+1)/2}
 \le3p^{q-n^2/8}\le\frac13.
\]
Here $n\ge2q+5$ implies $n^2\ge8q+16$.

Fix $1\le h\le h_0$ and put $D_h=(q-1)h-1$.
Failure of \eqref{eq:expansion} at an $h$-space $U$ means that all
$M_tU$ lie in some $D_h$-space $P'$.
For a fixed pair $(U,P')$, the probability is at most
$p^{q(hD_h-hn+\binom h2)}$.
Counting both subspaces gives failure probability at most
\[
 9p^{h(n-h)+D_h(n-D_h)+q(hD_h-hn+\binom h2)}.
\]
The exponent equals
\[
 -n+\left(\frac{3q}{2}-2\right)h^2
     +\left(\frac q2-2\right)h-1
 \le -n+2qh_0^2\le-h_0-4.
\]
Summing over $h$ gives at most $9h_0p^{-h_0-4}\le1/27$.
The two failure probabilities sum to less than one.
\end{proof}

\section{Avoidance by projection}

\begin{lemma}[Avoidance in a restricted map space]\label{lem:avoidance}
Let \(p\) be an odd prime, let \(m\ge p^6\) be an integer, and put
\[
 b=m+\lfloor\log_p m\rfloor-6,\qquad K=4p^{b-m+4}.
\]
Let \(E,O\) be vector spaces over \(\mathbb F_p\) with
\(m-1\le d=\dim E\le b\) and \(\dim O=m\).
Let \(\ell\in E^*\), let \(Y\subset E\) satisfy \(\ell(y)=1\) for every
\(y\in Y\), and let \(a:Y\to O\) be arbitrary.
Suppose \(\mathcal L\le\operatorname{Hom}(E,O)\) satisfies
\[
 \dim(\mathcal L|_U)\ge(m-1)\dim U\qquad(U\le E),
 \quad
 \mathcal L|_U=\{F|_U:F\in\mathcal L\}.
\]
For uniform \(T\in\mathcal L\),
\[
 \mathbb P[Ty\ne a(y)\text{ for every }y\in Y]
 \ge \tfrac12p^{-K}>\tfrac14p^{-m}.
\]
\end{lemma}

\begin{proof}
Choose a uniform three-dimensional \(P\le O\), independently of \(T\), and set
\[
 \pi:O\to O/P,\qquad \overline T=\pi T,\qquad
 S=\{y\in Y:\overline Ty=\pi a(y)\}.
\]
For independent \(y_1,\ldots,y_h\in Y\), the possible restrictions of \(\overline T\)
to their span have codimension at most \(h\) in
\(\operatorname{Hom}(\langle y_1,\ldots,y_h\rangle,O/P)\).
The conditional distribution is uniform on this image, so
\begin{equation}\label{eq:projected-survival}
 \mathbb P[y_1,\ldots,y_h\in S\mid P]\le p^{-(m-4)h}.
\end{equation}
Since every \(y\in Y\) is nonzero,
\(\mathbb E|S|\le p^{d-m+4}\le K/4\), and hence
\(\mathbb P(|S|>K)\le1/4\).

Let \(F_2\) be the event that \(|S|\le K\) but \(a|_S\) has no linear
extension to \(\langle S\rangle\).
This event supplies an independent subset
\(\{y_1,\ldots,y_h\}\subset S\), \(h\le K\), and coefficients \(c_i\) such that
\[
 y=\sum_i c_i y_i\in S,\qquad
 0\ne\delta=a(y)-\sum_i c_i a(y_i)\in P.
\]
Order each independent subset canonically. There are at most \(p^{dh}/h!\)
such subsets and \(p^h\) coefficient vectors. For each fixed nonzero \(\delta\),
\(\mathbb P(\delta\in P)=(p^3-1)/(p^m-1)\le2p^{3-m}\).
Combining this with \eqref{eq:projected-survival} and averaging over \(P\) gives
\begin{equation}\label{eq:extension-error}
 \mathbb P(F_2)\le
 2p^{3-m}\sum_{h=1}^K\frac{p^{(d-m+5)h}}{h!}.
\end{equation}

For fixed \(P\), the space
\(\mathcal L_P=\mathcal L\cap\operatorname{Hom}(E,P)\)
has codimension at most \(d\) in \(\operatorname{Hom}(E,P)\), by the hypothesis
with \(U=E\).
For \(\mu\in P^*\) put
\[
 B_\mu=\{u\in E:\mu(Fu)=0\text{ for all }F\in\mathcal L_P\}.
\]
If \(\mu_1,\mu_2,\mu_3\) is a basis of \(P^*\), the evaluation functionals
\(F\mapsto\mu_i(Fu)\), \(u\in B_{\mu_i}\), give a direct sum of subspaces in
the annihilator of \(\mathcal L_P\) in \(\operatorname{Hom}(E,P)^*\).
Indeed, test a linear relation on maps with image in each dual basis
direction of \(P\). Thus \(\sum_i\dim B_{\mu_i}\le d\).
Choose \(\lambda=\lambda(P)\) with \(B=B_\lambda\) of dimension at most \(d/3\).
This choice depends only on \(P\).

Let \(F_3\) be the event that \(|S|\le K\) and \(\langle S\rangle\cap B\ne\{0\}\).
Conditional on \(P\), the number of ordered independent \(h\)-tuples whose
span meets \(B\) nontrivially is at most \(p^h|B|p^{d(h-1)}\):
choose a nonzero coefficient vector \(c\), the vector \(\sum_i c_i y_i\in B\),
and all entries except one whose coefficient is nonzero.
The condition is invariant under permutation, so divide this count by \(h!\)
to count independent subsets. By \eqref{eq:projected-survival},
\begin{equation}\label{eq:obstruction-error}
 \mathbb P(F_3\mid P)\le
 p^{-2d/3}\sum_{h=1}^K\frac{p^{(d-m+5)h}}{h!}.
\end{equation}

Our parameters satisfy
\[
 b\ge m,\qquad K=4p^{\lfloor\log_p m\rfloor-2}\le4m/p^2\le m-1,
 \qquad p^{d-m+5}\le m/p.
\]
Moreover \(e^{m/p}\le p^{m/3}\) for \(p\ge3\), so
\[
 \sum_{h=1}^K\frac{p^{(d-m+5)h}}{h!}
 \le\exp(p^{d-m+5})\le p^{m/3}.
\]
Consequently \(\mathbb P(F_2)\le2p^{3-2m/3}\le1/8\) and
\(\mathbb P(F_3)\le p^{(2-m)/3}\le1/8\).
With probability at least \(1/2\), the projected data \((P,\overline T)\)
therefore satisfy
\[
 |S|\le K,\qquad U:=\langle S\rangle,\qquad U\cap B=\{0\},
 \qquad a|_S=\alpha|_S\text{ for some linear }\alpha:U\to O.
\]

Fix such data and choose a lift \(T_0\in\mathcal L\) of \(\overline T\).
Conditionally, \(T=T_0+F\) with \(F\) uniform in \(\mathcal L_P\).
Since \(S\) spans \(U\), the map \(g=\alpha-T_0|_U\) takes values in \(P\).
The map
\[
 \rho:\mathcal L_P\to U^*,\qquad \rho(F)=(\lambda F)|_U
\]
is onto: any nonzero vector annihilating its image would belong to \(U\cap B\).
Thus \(\rho(F)=\lambda g+\ell|_U\) has conditional probability
\(p^{-\dim U}\ge p^{-K}\).
On this event \(\lambda(Ty-a(y))=\ell(y)=1\) for \(y\in S\);
for \(y\in Y\setminus S\), the projected values already differ.
The avoidance probability is at least \(\tfrac12p^{-K}\), and \(K\le m-1\)
gives the final inequality.
\end{proof}

\section{The single-pencil bound}

\begin{proof}[Proof of Theorem~\ref{thm:single}]
Fix $m\ge p^6$, write $b=b_m$, and fix $R$.
It suffices to take
\begin{equation}\label{eq:single-ambient}
 \begin{split}
 n\ge\max\{&
 2m(b+1)^2+b+5,\;
 4(m-1)(b+1)+8m+8,\\
 &2R+2m+2\lceil\log_p R\rceil+2\}.
 \end{split}
\end{equation}
Apply Lemma~\ref{lem:expansion} with $q=m$ and $h_0=b+1$.
Let $Q$ be its quadratic map and $A=Q^{-1}(0)$; then
$\VC(A)\le1$ by Lemma~\ref{lem:quadratic-vc}.

Fix representatives $g_1,\ldots,g_r$, $r\le R$, and put
$W=\operatorname{span}(g_1,\ldots,g_r)$.
Since each nonzero $M_a=\sum_ta_tM_t$ has kernel of size at most $p^{n/2}$,
\[
 \left|W\cup\bigcup_{\substack{i\in[r]\\a\in\Fp^m\setminus\{0\}}}
       (g_i+\ker M_a)\right|
 <p^R+Rp^{m+n/2}<p^n.
\]
The last inequality follows from \eqref{eq:single-ambient}.
Choose $x$ outside this union.
Then $M_1(x-g_i),\ldots,M_m(x-g_i)$ are independent for every $i$,
and there is $\ell\in G^*$ with $\ell(x)=1$ and $\ell(W)=0$.

Suppose $H$ has codimension $s<(m-1)(b+1)$ and admits good cosets
$\Omega$ as in \eqref{eq:packing} at error $\epsilon_m$.
Our rank margin permits Lemma~\ref{lem:rigidity}.
Choose a matching index $i(C)$ on each good coset, and put
\[
 Y=\{x-g_{i(C)}:C\in\Omega\},\qquad E=\operatorname{span}(Y),
 \qquad d=\dim E.
\]
For every $y\in Y$ we have $\ell(y)=1$ and $M_ty\in H^\perp$.
Moreover each good coset lies in the corresponding equality locus
\[
 Z(y)=\{z:Q(z+x)=Q(z+x-y)\}.
\]
Its defining affine-linear map has rank $m$ by the choice of $x$,
so $|Z(y)|=p^{n-m}$. Coverage implies
\[
 |Y|\ge(1-\epsilon_m)p^m=p^m-\frac14,
 \qquad |Y|\ge p^m.
\]
As $Y\subseteq\{u\in E:\ell(u)=1\}$, we obtain $d\ge m+1$.
On the other hand, $M_tE\subseteq H^\perp$ for every $t$.
If $d\ge b+1$, expansion of a $(b+1)$-space in $E$ contradicts
$s<(m-1)(b+1)$. Thus $m+1\le d\le b$.

For $z\in G$ define $T_z:E\to\Fp^m$ by $T_z(u)=2\beta(z,u)$,
and let $\mathcal L$ be the image of $z\mapsto T_z$.
A uniform $z$ gives a uniform element of $\mathcal L$.
For every $U\le E$,
\[
 \dim(\mathcal L|_U)=\dim\left(\sum_tM_tU\right)\ge(m-1)\dim U,
\]
since the evaluation map has kernel $(\sum_tM_tU)^\perp$.
Set $a(y)=Q(x-y)-Q(x)$. By \eqref{eq:polarization},
$z\in Z(y)$ exactly when $T_zy=a(y)$.
Lemma~\ref{lem:avoidance} therefore leaves a fraction greater than
$p^{-m}/4=\epsilon_m$ outside $\bigcup_{y\in Y}Z(y)$, contradicting
the coverage by good cosets.

For $k\ge2$, this obstruction implies
$\Pack(\epsilon_m;R,D)\Rightarrow D\ge(m-1)(b_m+1)$:
choose $n$ above both the threshold in Definition~\ref{def:packing}
and \eqref{eq:single-ambient}.
If $\epsilon\le\epsilon_m$, a packing at error $\epsilon$ is also one
at error $\epsilon_m$, with the same $R,D$.
Taking $m=\lfloor\log_p(1/(4\epsilon))\rfloor$ proves
\eqref{eq:single-bound}, using $\lfloor\log_p m\rfloor\ge\log_p m-1$.
Finally $m=L-\log_p4-\theta$ for some $0\le\theta<1$, which gives
\eqref{eq:single-asymptotic}.
\end{proof}

\section{Two tagged pencils}\label{sec:two-tag}

For quadratic maps $Q_0,Q_1:V\to\mathbb F_p^m$, set
\[
 A(Q_0,Q_1)
 =\bigl(\{0\}\times Q_0^{-1}(0)\bigr)
  \cup\bigl(\{1\}\times Q_1^{-1}(0)\bigr)
 \subseteq \mathbb F_p\oplus V.
\]

\begin{lemma}\label{lem:tagged-vc}
If the coordinates of $Q_0,Q_1$ are affine quadratic polynomials, then
$\operatorname{VC}_2(A(Q_0,Q_1))\le2$.
\end{lemma}
\begin{proof}
Suppose a $3\times3$ grid is shattered, with row tags $\alpha_i$ and
column tags $\beta_j$. The full pattern implies
$I+J+\gamma\subseteq\{0,1\}$, where
$I=\{\alpha_1,\alpha_2,\alpha_3\}$ and
$J=\{\beta_1,\beta_2,\beta_3\}$.
A two-element subset of $\mathbb F_p$ has no nonzero translational
stabilizer: such a translation would swap its elements and give
$2\tau=0$. Hence one of $I,J$ is a singleton. Transposing the grid, assume
$|J|=1$.

If $|I|=2$, choose two rows with equal tags. Every pattern with a
nonempty entry in each row has the same tag shift as the full pattern.
Delete one corner of a rectangle in these two rows. All four rectangle
points use the same pencil in both patterns. By \eqref{eq:rectangle},
the full pattern makes the fixed rectangle sum zero, and the three
surviving corners then force the fourth to vanish, a contradiction.

If $|I|=1$, every nonempty pattern uses one pencil throughout the grid.
Let $Q_s$ be the pencil used by the full pattern. Every rectangle sum
for $Q_s$ vanishes, so all nine single-point-deletion patterns must use
$Q_{1-s}$. For any rectangle, choose a deleted point outside it; the four
surviving corners make that rectangle sum for $Q_{1-s}$ zero. Thus every
rectangle sum vanishes for this pencil too, so it also cannot realize
a single-point deletion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two-tag}]
Fix $m\ge2$, $0<\epsilon\le p^{-m-1}/10$, and a finite $R$.
For all sufficiently large $n$, Lemma~\ref{lem:expansion} supplies
$2m$ symmetric matrices $M_j^s$ on $V=\mathbb F_p^n$, with
$s\in\{0,1\}$ and $j\in[m]$, whose nonzero combinations have rank
at least $r_0=\lceil n/2\rceil$ and satisfy
\begin{equation}\label{eq:combined-expansion}
 \dim\left(\sum_{s,j}M_j^sW\right)
 \ge(2m-1)\dim W
 \qquad(1\le\dim W\le2m).
\end{equation}
We also take $r_0\ge4m^2+4$.
Set $Q_s(v)=(v^\top M_j^sv)_{j\in[m]}$ and $A=A(Q_0,Q_1)$.
The preceding lemma gives $\operatorname{VC}_2(A)\le2$.

For later use, if $\dim U_0=\dim U_1=m$, put $W=U_0+U_1$ and
$h=\dim W$. Taking a complement of $U_s$ in $W$ for each $s$ and
using \eqref{eq:combined-expansion} gives
\begin{equation}\label{eq:joint-images}
 \dim\left(\sum_jM_j^0U_0+\sum_jM_j^1U_1\right)
 \ge(2m-1)h-2m(h-m)
 =2m^2-h\ge2m(m-1).
\end{equation}

Fix representatives $g_i=(t_i,g_i')$, $1\le i\le r\le R$.
The union
\[
 \bigcup_{\substack{i\in[r],\,s\in\{0,1\}\\
                    a\in\mathbb F_p^m\setminus\{0\}}}
 \left(g_i'+\ker\left(\sum_j a_jM_j^s\right)\right)
\]
has size less than $2Rp^{m+n/2}\le p^n$ for sufficiently large $n$.
Choose $x'$ outside it and set $x=(0,x')$. Thus, for every $i,s$,
the vectors $(M_j^s(x'-g_i'))_{j\in[m]}$ are independent.

Suppose a subspace $H\le\mathbb F_p\oplus V$ of codimension
$D<2m(m-1)$ admits good cosets covering at least
$(1-\epsilon)|\mathbb F_p\oplus V|$, each with disagreement at most
$\epsilon|C|$ from a representative. Put
\[
 H_0=\{v:(0,v)\in H\},\qquad
 s_0=\operatorname{codim}_V H_0\le D,\qquad d=n-s_0.
\]
Our rank choice gives $r_0\ge2D+4m+4$.
Every nonempty piece of a coset in a tag slice has the form
$\{s\}\times\Pi$, where $\Pi$ is an $H_0$-coset, and has size at least
$|C|/p$. On each slice $s\in\{0,1\}$, the good pieces cover at least
$(1-p\epsilon)p^n$ points, and each has disagreement at most
\begin{equation}\label{eq:piece-error}
 p\epsilon|\Pi|\le p^{-m}|\Pi|/10.
\end{equation}

Let $g=(t,g')$ match such a piece. If $s+t\notin\{0,1\}$,
Lemma~\ref{lem:counts} gives disagreement at least
$(p^{-m}-p^{-2m-2})|\Pi|>p^{-m}|\Pi|/10$.
If $s+t=s'\ne s$ with $s'\in\{0,1\}$, apply the same lemma to
$Q_s(\,\cdot+x')$ and to the joint map
$(Q_s(\,\cdot+x'),Q_{s'}(\,\cdot+g'))$. Subtracting the joint zero
count from the first zero count gives disagreement at least
\[
 p^{d-m}-p^{d-2m}-2p^{d-2m-2}
 \ge \frac{70}{81}p^{d-m},
\]
again contradicting \eqref{eq:piece-error}. Thus $t=0$.
Lemma~\ref{lem:rigidity} now yields
\begin{equation}\label{eq:slice-rigidity}
 M_j^s(x'-g')\in H_0^\perp,\qquad
 Q_s(z+x')=Q_s(z+g')\quad(z\in\Pi).
\end{equation}

Let $Y_s$ be the set of differences $x'-g_i'$ used on the good
pieces of slice $s$. For each $y\in Y_s$, the equality locus
\[
 Z_s(y)=\{z\in V:Q_s(z+x')=Q_s(z+x'-y)\}
\]
has exactly $p^{n-m}$ points: its affine-linear defining map has
rank $m$ by the choice of $x'$. Equations \eqref{eq:slice-rigidity}
and the slice coverage imply
\[
 |Y_s|\ge(1-p\epsilon)p^m\ge p^m-\frac1{10}>p^{m-1}.
\]
Choose an $m$-dimensional $U_s\le\operatorname{span}(Y_s)$.
Then $M_j^sU_s\subseteq H_0^\perp$ for all $j,s$, so
\eqref{eq:joint-images} gives
$s_0\ge2m(m-1)>D$, a contradiction.

For fixed $m,R$ this construction works in every sufficiently large
ambient dimension. Since $\VC(A)\le2$, it disproves
$\Pack(\epsilon;R,D)$ for $k\ge3$ whenever $D<2m(m-1)$. For
$0<\epsilon\le p^{-3}/10$, take
\[
 m=\left\lfloor\log_p\frac1{10p\epsilon}\right\rfloor\ge2.
\]
Then $\epsilon\le p^{-m-1}/10$. With
$L=\log_p(1/\epsilon)$ and $c_p=\log_p(10p^2)$, one has
$m\ge L-c_p\ge1$, and hence
\[
 D\ge2m(m-1)\ge2(L-c_p)(L-c_p-1)
 =2L^2-O_p(L).
\]
\end{proof}

\begin{remark}
With the explicit bound in Lemma~\ref{lem:expansion}, it suffices to take
\[
 n\ge\max\{16m^3+2m+4,\;2m+2\lceil\log_p(2R)\rceil\}.
\]
At equality in the second bound, the exceptional union is still strictly
smaller than $p^n$, since it contains fewer than $2Rp^m$ affine kernels.
\end{remark}

\section*{Acknowledgements}
The proof outline of the original draft was developed and checked with
assistance from Danus, an automated proof-search and verification system.
The exposition and refinements in this version were prepared with
assistance from ChatGPT.

\end{document}